\documentclass[reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks,
  pdftitle={Pairwise Distinctness of the Multithreshold Graph Classes C\_t},
  pdfauthor={Linh V. H. Le}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\title[Pairwise distinctness of the multithreshold graph classes $C_t$]{Pairwise Distinctness of the Multithreshold\\ Graph Classes $C_t$}

\author{Linh V. H. Le}
\address{Unaffiliated, USA}
\email{vhlinhle@gmail.com}

\begin{document}

\begin{abstract}
For each real parameter $t > 1$, let $C_t$ denote the class of finite simple $(-1, 1, t)$-threshold graphs. Answering a question of Jamison, Puleo proved that the classes $\{C_{2^k} : k \ge 3\}$ are pairwise distinct, and asked whether there are uncountably many distinct classes $C_t$ (Open Question~2) and whether distinct parameters $t, t' > 1$ can ever yield $C_t = C_{t'}$ (Open Question~3). We resolve both questions completely by showing that $C_t \neq C_{t'}$ for all real numbers $1 < t < t'$. The proof combines an affine complement involution fixing $t = 3$, the exact threshold cutoff $3K_2 \in C_t \iff t > 3$, and a family of Toeplitz split graphs $H_{a,b}$ whose sharp rational cutoffs $c = 1 + 2b/a$ are dense in $(1, 3)$, enforced by a single $5 \times 4$ cross-adjacency pattern telescoped along addition by $b$ modulo $a + b$.
\end{abstract}

\maketitle

\section{Introduction}

Multithreshold graphs were introduced by Jamison and Sprague~\cite{JS20} as a multi-interval generalization of the classical threshold graphs of Chv\'atal and Hammer~\cite{CH77}. Given strictly increasing real thresholds $\theta_1 < \theta_2 < \dots < \theta_k$, a finite simple undirected graph $G = (V, E)$ is a \emph{$(\theta_1, \dots, \theta_k)$-threshold graph} if there exists a vertex ranking $r : V \to \R$ such that for all distinct $u, v \in V$, we have $uv \in E$ if and only if $\theta_i \le r(u) + r(v)$ holds for an odd number of indices $i \in \{1, \dots, k\}$. When $k \in \{1, 2\}$, affine transformations of the vertex ranks identify all choices of thresholds, so the resulting graph class does not depend on the threshold tuple.

For $k = 3$, an increasing affine transformation fixes the first two thresholds at $-1$ and $1$ and leaves a single real parameter $t > 1$, yielding the class $C_t$ of finite simple graphs $G = (V, E)$ admitting a ranking $r : V \to \R$ such that for all distinct $u, v \in V$,
\[
  uv \in E \iff r(u) + r(v) \in [-1, 1) \cup [t, \infty).
\]
Answering a question of Jamison (who offered a $\$50$ bounty), Puleo~\cite{Pul20} analyzed disjoint matchings $pK_2$ (showing $pK_2 \in C_t$ for $t > 2p - 3$ in Lemma~1 and $t > 2p - 5$ whenever $pK_2 \in C_t$ for $p \ge 4$ in Lemma~2) to prove in Corollary~4 that the classes $\{C_{2^k} : k \ge 3\}$ are pairwise distinct. In Section~4 of~\cite{Pul20}, Puleo remarked that it remained unclear whether the family $\{C_t : t > 1\}$ is countable or uncountable, while noting that it ``seems plausible that $C_t \neq C_{t'}$ whenever $t, t'$ are distinct real numbers exceeding $1$''; Theorem~\ref{thm:main} confirms this and settles both of his ensuing questions:
\begin{quote}
\emph{Open Question~2.} Are there uncountably many distinct classes $C_t$?\\
\emph{Open Question~3.} Are there distinct real numbers $t, t' > 1$ such that $C_t = C_{t'}$?
\end{quote}

\begin{theorem}\label{thm:main}
For all real numbers $1 < t < t'$, we have $C_t \neq C_{t'}$. In particular, Open Question~3 of Puleo~\cite{Pul20} has a negative answer, and Open Question~2 has an affirmative answer: there are $2^{\aleph_0}$ distinct classes $C_t$ for $t \in (1, \infty)$.
\end{theorem}

Section~\ref{sec:duality} reduces to strict open-band representations, establishes complement duality across the self-dual threshold $t = 3$, and determines the exact cutoff of $3K_2$. Section~\ref{sec:toeplitz} constructs the Toeplitz split graphs $H_{a,b}$ with dense rational cutoffs in $(1, 3)$, combining a scaled lattice ranking above $c = 1 + 2b/a$ with a $5 \times 4$ band-forcing lemma and cyclic telescoping at or below $c$. Section~\ref{sec:proof} combines these results to prove Theorem~\ref{thm:main}.

\section{Strict Representations, Complement Duality, and $3K_2$}\label{sec:duality}

Throughout, a graph $G = (V, E)$ is finite, simple, and undirected, and membership in $C_t$ is plainly invariant under graph isomorphism. Given $t > 1$ and $r : V \to \R$, write $s(u, v) = r(u) + r(v)$ for distinct $u, v \in V$, and define the four open bands
\[
  L = (-\infty, -1), \qquad R = (-1, 1), \qquad M = (1, t), \qquad Y = (t, \infty).
\]
Call $r$ a \emph{strict $(-1, 1, t)$-representation} of $G$ if $s(u, v) \in R \cup Y$ for every $uv \in E$ and $s(u, v) \in L \cup M$ for every non-edge $uv \notin E$ ($u \neq v$). Because the edge set $[-1, 1) \cup [t, \infty)$ is closed on the left and open on the right at each threshold, a tiny uniform upward shift clears all boundary hits simultaneously.

\begin{lemma}\label{lem:strict}
For every graph $G$ and every $t > 1$, we have $G \in C_t$ if and only if $G$ admits a strict $(-1, 1, t)$-representation.
\end{lemma}

\begin{proof}
Sufficiency is immediate since $R \cup Y \subset [-1, 1) \cup [t, \infty)$ is disjoint from $L \cup M$. Conversely, let $r : V \to \R$ be a $(-1, 1, t)$-representation of $G$, let $\Sigma = \{r(u) + r(v) : u, v \in V,\, u \neq v\}$, and set
\[
  \delta = \min\bigl(\{1\} \cup \{\theta - s : \theta \in \{-1, 1, t\},\ s \in \Sigma,\ s < \theta\}\bigr) > 0.
\]
Setting $r'(v) = r(v) + \delta/4$ shifts every pair sum $s \in \Sigma$ to $s' = s + \delta/2 \in (s, s + \delta)$, which carries $(-\infty, -1)$ into $L$, $[-1, 1)$ into $R$, $[1, t)$ into $M$, and $[t, \infty)$ into $Y$.
\end{proof}

In any strict $(-1, 1, t)$-representation, every edge sum exceeds $-1$ (and lies in $R$ if it is below $t$, or in $Y$ if it exceeds $1$), while every non-edge sum is below $t$ (and lies in $L$ if it is below $1$, or in $M$ if it exceeds $-1$). We refer repeatedly to the resulting \emph{monotone threshold trap}: if $e$ is an edge, $f$ is a non-edge, and $s(e) \le s(f)$, then $s(f) \ge s(e) > -1$ forces $s(f) \in M$ (so $1 < s(f) < t$), which in turn forces $s(e) < t$ and hence $s(e) \in R$ (so $-1 < s(e) < 1 < s(f)$).

Comparing the widths of the two bounded bands $R$ (width $2$) and $M$ (width $t - 1$) reveals an affine symmetry exchanging graphs with their complements $\overline{G}$.

\begin{lemma}\label{lem:involution}
The map $\tau : (1, \infty) \to (1, \infty)$ defined by $\tau(t) = \frac{t + 3}{t - 1} = 1 + \frac{4}{t - 1}$ is a strictly decreasing involution with fixed point $\tau(3) = 3$, and for every graph $G$ and every $t > 1$,
\[
  G \in C_t \iff \overline{G} \in C_{\tau(t)}.
\]
\end{lemma}

\begin{proof}
Direct algebra verifies that $\tau(t) > 1$, $\tau(\tau(t)) = t$, $\tau(3) = 3$, and $\tau$ is strictly decreasing on $(1, \infty)$. Given a strict $(-1, 1, t)$-representation $r$ of $G$ (Lemma~\ref{lem:strict}), set $r'(v) = \frac{t + 1 - 4r(v)}{2(t - 1)}$. Pair sums transform by the strictly decreasing affine bijection $\varphi(s) = \frac{t + 1 - 2s}{t - 1}$, which satisfies $\varphi(-1) = \tau(t)$, $\varphi(1) = 1$, and $\varphi(t) = -1$. Thus $\varphi$ sends $L \to (\tau(t), \infty)$, $R \to (1, \tau(t))$, $M \to (-1, 1)$, and $Y \to (-\infty, -1)$, so $r'$ is a strict $(-1, 1, \tau(t))$-representation of $\overline{G}$. Applying the same transformation at $\tau(t)$ gives the converse.
\end{proof}

Because $\tau$ exchanges $(1, 3)$ with $(3, \infty)$ while fixing $3$, we next pin down a separator at the self-dual threshold $t = 3$. In doing so, we also confirm the $p = 3$ case of Puleo's computationally supported conjecture~\cite[Section~2]{Pul20} that $pK_2 \notin C_t$ for $t \le 2p - 3$.

\begin{lemma}\label{lem:3k2}
For every $t > 1$, we have $3K_2 \in C_t$ if and only if $t > 3$, and $\overline{3K_2} \in C_t$ if and only if $1 < t < 3$.
\end{lemma}

\begin{proof}
For $t > 3$, Lemma~1 of~\cite{Pul20} with $p = 3$ directly gives $3K_2 \in C_t$. Conversely, suppose $3K_2 \in C_t$ for some $t > 1$, and fix a strict $(-1, 1, t)$-representation $r$ on its three disjoint edges $x_1 y_1, x_2 y_2, x_3 y_3$. Label endpoints so that $r(x_i) \le r(y_i)$ for each $i$, and order the edges so that $r(y_1) \le r(y_2) \le r(y_3)$.

For $i \in \{1, 2\}$, the non-edge $y_i y_3$ yields $s(x_i, y_i) \le 2r(y_i) \le s(y_i, y_3) < t$, so both edges $x_1 y_1$ and $x_2 y_2$ lie in $R = (-1, 1)$. We also have $r(x_2) < r(x_1)$, since otherwise
\[
  -1 < s(x_1, y_1) \le s(x_2, y_1) \le s(x_2, y_2) < 1
\]
would force the non-edge $x_2 y_1$ into $R$. From $r(x_2) < r(x_1) \le r(y_1) \le r(y_2) \le r(y_3)$, we read off four non-edge inequalities: $s(x_1, y_2) > s(x_2, y_2) > -1$ puts $x_1 y_2 \in M$, so $s(x_1, y_2) > 1$; $s(x_2, y_3) \ge s(x_2, y_2) > -1$ puts $x_2 y_3 \in M$, so $s(x_2, y_3) > 1$; $s(x_1, x_2) < 2r(x_1) \le s(x_1, y_1) < 1$ puts $x_1 x_2 \in L$, so $s(x_1, x_2) < -1$; and $s(y_2, y_3) < t$. Combining them gives
\[
  t > s(y_2, y_3) = s(x_1, y_2) + s(x_2, y_3) - s(x_1, x_2) > 1 + 1 - (-1) = 3.
\]
The characterization of $\overline{3K_2}$ follows immediately from Lemma~\ref{lem:involution} since $\tau(3) = 3$.
\end{proof}

\section{Toeplitz Split Graphs and Dense Separation on $(1, 3)$}\label{sec:toeplitz}

To distinguish arbitrarily close parameters in $(1, 3)$, we encode any rational cutoff $c = 1 + 2b/a \in (1, 3)$ into a translation-invariant split graph whose cross-adjacencies depend only on index differences. Fix integers $a$ and $b$ satisfying $2 \le b \le a - 3$ (so $a \ge 5$), set
\[
  c = 1 + \frac{2b}{a} \in (1, 3), \qquad I = \{-a, -a + 1, \dots, 3a - 4\} \subset \Z,
\]
and define the split graph $H_{a,b}$ on the disjoint union $A \sqcup B$, where $A = \{\alpha_u : u \in I\}$ is an independent set, $B = \{\beta_v : v \in I\}$ is a clique, and for all $u, v \in I$,
\[
  \alpha_u \beta_v \in E(H_{a,b}) \iff u - v \in (-a, 0) \cup (b, \infty).
\]

\begin{proposition}\label{prop:upper}
For all integers $2 \le b \le a - 3$ and every $t' \in (c, c + 2/a]$, we have $H_{a,b} \in C_{t'}$.
\end{proposition}

\begin{proof}
Define $y : V(H_{a,b}) \to \Q$ by $y(\alpha_u) = 2u/a - 8$ and $y(\beta_v) = 9 - 2v/a$ for $u, v \in I$. Because $-a \le u \le 3a - 4$, we have $-2 \le 2u/a < 6$. Hence every pair inside the independent set $A$ has prototype sum $y(\alpha_u) + y(\alpha_{u'}) < 6 + 6 - 16 = -4 < -1$, and every pair inside the clique $B$ has sum $y(\beta_v) + y(\beta_{v'}) > 18 - 6 - 6 = 6 > c + 2/a$ (as $c < 3$). For a cross pair $\alpha_u \beta_v$ with $\delta = u - v \in \Z$, we have
\[
  y(\alpha_u) + y(\beta_v) = 1 + \frac{2\delta}{a} \in
  \begin{cases}
    (-\infty, -1], & \delta \le -a \quad (\text{non-edge}),\\
    [-1 + 2/a,\, 1 - 2/a], & -a < \delta < 0 \quad (\text{edge}),\\
    [1, c], & 0 \le \delta \le b \quad (\text{non-edge}),\\
    [c + 2/a, \infty), & \delta \ge b + 1 \quad (\text{edge}).
  \end{cases}
\]
Thus for every pair of distinct vertices $x, z \in V(H_{a,b})$, the prototype sum $S_0 = y(x) + y(z)$ satisfies $|S_0| \le 1 - 2/a$ or $S_0 \ge c + 2/a$ when $xz \in E(H_{a,b})$, and $S_0 \le -1$ or $1 \le S_0 \le c$ when $xz \notin E(H_{a,b})$.

Now fix $t' \in (c, c + 2/a]$, set $\mu = 1 + (t' - c)/4$, so $1 < \mu \le 1 + 1/(2a)$, and define $r(x) = \mu\, y(x)$. Scaling $S_0$ by $\mu$ satisfies all four strict band inequalities: if $S_0 \le -1$, then $\mu S_0 \le -\mu < -1$; if $|S_0| \le 1 - 2/a$, then
\[
  |\mu S_0| \le \Bigl(1 + \frac{1}{2a}\Bigr)\Bigl(1 - \frac{2}{a}\Bigr) = 1 - \frac{3}{2a} - \frac{1}{a^2} < 1;
\]
if $1 \le S_0 \le c$, then $1 < \mu \le \mu S_0 \le \mu c = c + \frac{c}{4}(t' - c) < c + \frac{3}{4}(t' - c) < t'$ since $c < 3$; and if $S_0 \ge c + 2/a$, then $\mu S_0 > c + 2/a \ge t'$. Therefore $r$ is a strict $(-1, 1, t')$-representation of $H_{a,b}$, so $H_{a,b} \in C_{t'}$.
\end{proof}

To prove the matching lower bound $H_{a,b} \notin C_t$ for $1 < t \le c$, we extract a single $5 \times 4$ cross-adjacency matrix
\[
  P = \begin{pmatrix}
    0 & 1 & 0 & 1 \\
    0 & 0 & 0 & 0 \\
    1 & 0 & 0 & 0 \\
    0 & 0 & 1 & 1 \\
    1 & 1 & 1 & 0
  \end{pmatrix}
\]
whose rows and columns are indexed by $\{0, \dots, 4\}$ and $\{0, \dots, 3\}$.

\begin{lemma}\label{lem:forcing}
Let $1 < t < 3$, and let $p_0, \dots, p_4, q_0, \dots, q_3 \in \R$ have sums $S_{ij} = p_i + q_j$ ($0 \le i \le 4$, $0 \le j \le 3$) such that $S_{ij} \in R \cup Y$ whenever $P_{ij} = 1$ and $S_{ij} \in L \cup M$ whenever $P_{ij} = 0$. Then $S_{00} > 1$ and $S_{10} < -1$.
\end{lemma}

\begin{proof}
Exchanging $p_0 \leftrightarrow p_3$ and $q_1 \leftrightarrow q_2$ preserves $P$, fixes $S_{10}$, and swaps $S_{00} \leftrightarrow S_{30}$. We may therefore assume $q_1 \le q_2$ and prove $S_{00} > 1$, $S_{30} > 1$, and $S_{10} < -1$ simultaneously, splitting according to the position of $q_3$ relative to $q_1 \le q_2$. Throughout, we write $(i, j) \in B$ to mean $S_{ij} \in B$ for a band $B \in \{L, R, M, Y\}$.

First suppose $q_1 \le q_2 \le q_3$. In row~$0$, we have $S_{01} \le S_{02}$ on edge $(0, 1)$ and non-edge $(0, 2)$, so the monotone threshold trap gives $(0, 1) \in R$ and $(0, 2) \in M$; then $S_{03} \ge S_{02} > 1$ forces the edge $(0, 3) \in Y$ ($S_{03} > t$). Comparing $(0, 3) \in Y$ with the non-edges $(2, 3)$ and $(4, 3)$ ($S_{23}, S_{43} < t < S_{03}$) yields $p_2 < p_0$ and $p_4 < p_0$. Hence the monotone threshold trap on $S_{20} < S_{00}$ places $(2, 0) \in R$ and $(0, 0) \in M$, while $S_{42} < S_{02} < t$ places the edge $(4, 2) \in R$. From $S_{01} < 1 < S_{00}$ we get $q_1 < q_0$, so $S_{21} < S_{20} < 1$ places $(2, 1) \in L$. Comparing $(2, 1) \in L$ with the edge $(4, 1)$ ($S_{21} < -1 < S_{41}$) gives $p_2 < p_4$, whence $S_{22} < S_{42} < 1$ places $(2, 2) \in L$. Meanwhile $S_{23} = S_{20} + S_{03} - S_{00} > -1 + t - t = -1$ places $(2, 3) \in M$, giving $q_3 - q_2 = S_{23} - S_{22} > 1 - (-1) = 2$. On the other hand, $q_2 - q_0 = S_{22} - S_{20} < -1 - (-1) = 0$ yields $S_{32} < S_{30} < t$ and thus $(3, 2) \in R$, which forces $S_{31} \le S_{32} < 1$ so $(3, 1) \in L$, and $S_{33} = S_{31} + S_{43} - S_{41} < -1 + t - (-1) = t$ so $(3, 3) \in R$. Then $q_3 - q_2 = S_{33} - S_{32} < 1 - (-1) = 2$, a contradiction.

Next suppose $q_1 \le q_3 \le q_2$. The monotone threshold trap on $S_{03} \le S_{02}$ gives $(0, 3) \in R$ and $(0, 2) \in M$, and on $S_{41} \le S_{43}$ gives $(4, 1) \in R$ and $(4, 3) \in M$; then $S_{42} \ge S_{43} > 1$ forces the edge $(4, 2) \in Y$. Comparing $(4, 2) \in Y$ with the non-edges $(1, 2)$ and $(2, 2)$ yields $p_1 < p_4$ and $p_2 < p_4$, so $S_{11}, S_{21} < S_{41} < 1$ and hence $(1, 1), (2, 1) \in L$. Then $S_{13} = S_{11} + S_{03} - S_{01} < -1 + 1 - (-1) = 1$ forces $(1, 3) \in L$, while $S_{00} = S_{20} + S_{01} - S_{21} > -1 + (-1) - (-1) = -1$ forces $(0, 0) \in M$ ($S_{00} > 1$). From $S_{03} < 1 < S_{00}$ we obtain $q_3 < q_0$, so $S_{30} > S_{33} > -1$ places $(3, 0) \in M$ ($S_{30} > 1$) and $S_{33} < S_{30} < t$ places $(3, 3) \in R$. It follows that $S_{31} \le S_{33} < 1$ gives $(3, 1) \in L$ and $S_{32} = S_{31} + S_{02} - S_{01} < -1 + t - (-1) = t$ gives $(3, 2) \in R$. Therefore $q_2 - q_3 = S_{32} - S_{33} < 2$, whence $S_{12} = S_{13} + (q_2 - q_3) < -1 + 2 = 1$ places $(1, 2) \in L$. Finally, since $t < 3$, we have $S_{10} = S_{12} + S_{00} - S_{02} < -1 + t - 1 = t - 2 < 1$, forcing $(1, 0) \in L$ ($S_{10} < -1$).

Finally suppose $q_3 \le q_1 \le q_2$. The monotone threshold trap on $S_{01} \le S_{02}$ gives $(0, 1) \in R$ and $(0, 2) \in M$, and on $S_{33} \le S_{31}$ gives $(3, 3) \in R$ and $(3, 1) \in M$; then $S_{32} \ge S_{31} > 1$ forces the edge $(3, 2) \in Y$. Comparing $(3, 2) \in Y$ with the non-edges $(1, 2)$ and $(2, 2)$ yields $p_1 < p_3$ and $p_2 < p_3$, so $S_{13}, S_{23} < S_{33} < 1$ and hence $(1, 3), (2, 3) \in L$, while $S_{11} = S_{13} + S_{01} - S_{03} < -1 + 1 - (-1) = 1$ places $(1, 1) \in L$. Comparing $(2, 3) \in L$ with the edge $(2, 0)$ ($S_{23} < -1 < S_{20}$) gives $q_3 < q_0$, so $S_{00} > S_{03} > -1$ and $S_{30} > S_{33} > -1$, placing both $(0, 0)$ and $(3, 0)$ in $M$ ($S_{00} > 1$ and $S_{30} > 1$). Since $t < 3$, we conclude that $S_{10} = S_{11} + S_{30} - S_{31} < -1 + t - 1 = t - 2 < 1$, placing $(1, 0) \in L$ ($S_{10} < -1$).
\end{proof}

\begin{proposition}\label{prop:lower}
For all integers $2 \le b \le a - 3$ and every $t \in (1, c]$, we have $H_{a,b} \notin C_t$.
\end{proposition}

\begin{proof}
Suppose for contradiction that $H_{a,b} \in C_t$ for some $t \in (1, c]$; since $c = 1 + 2b/a < 3$, we have $1 < t < 3$. By Lemma~\ref{lem:strict}, fix a strict $(-1, 1, t)$-representation $r$ of $H_{a,b}$, and write $S(u, v) = r(\alpha_u) + r(\beta_v)$ for $u, v \in I$.

Set $W = \{0, 1, \dots, a + b - 1\}$, $(\rho_0, \dots, \rho_4) = (0, -a, -a + 1, 1, b + 2)$, and $(\kappa_0, \dots, \kappa_3) = (0, 1, a, b)$. Using $2 \le b \le a - 3$ (so $a \ge 5$), every $u \in W$ satisfies
\[
  -a \le u - a < u + b + 2 \le a + 2b + 1 \le 3a - 5 < 3a - 4
\]
and $0 \le u < u + a \le 2a + b - 1 \le 3a - 4$, so the five vertices $\alpha_{u + \rho_i}$ ($0 \le i \le 4$) and four vertices $\beta_{u + \kappa_j}$ ($0 \le j \le 3$) all belong to $H_{a,b}$. Their cross index differences $(u + \rho_i) - (u + \kappa_j) = \rho_i - \kappa_j$ form the matrix
\[
  \begin{pmatrix}
    0 & -1 & -a & -b \\
    -a & -a - 1 & -2a & -a - b \\
    -a + 1 & -a & 1 - 2a & 1 - a - b \\
    1 & 0 & 1 - a & 1 - b \\
    b + 2 & b + 1 & b + 2 - a & 2
  \end{pmatrix}.
\]
Because $2 \le b \le a - 3$ (in particular, $-a < b + 2 - a \le -1 < 0$ and $0 < 2 \le b$), testing membership of each entry in $(-a, 0) \cup (b, \infty)$ reproduces the exact matrix $P$. Applying Lemma~\ref{lem:forcing} to $p_i = r(\alpha_{u + \rho_i})$ and $q_j = r(\beta_{u + \kappa_j})$ therefore yields, for every $u \in W$,
\[
  S(u, u) > 1 \qquad \text{and} \qquad S(u - a, u) < -1.
\]

Now define the bijection $\phi : W \to W$ by $\phi(u) = u + b$ for $0 \le u < a$ and $\phi(u) = u - a$ for $a \le u < a + b$ (addition of $b$ modulo $a + b$). For each of the $a$ indices $0 \le u < a$, we have $(u + b) - u = b \notin (-a, 0) \cup (b, \infty)$, so $\alpha_{u + b}\beta_u \notin E(H_{a,b})$ and hence $S(u + b, u) < t$, giving
\[
  r(\alpha_u) - r(\alpha_{\phi(u)}) = S(u, u) - S(u + b, u) > 1 - t.
\]
For each of the $b$ indices $a \le u < a + b$, we have
\[
  r(\alpha_u) - r(\alpha_{\phi(u)}) = S(u, u) - S(u - a, u) > 1 - (-1) = 2.
\]
Summing over all $u \in W$ telescopes the left-hand side to zero:
\[
  0 = \sum_{u \in W} \bigl(r(\alpha_u) - r(\alpha_{\phi(u)})\bigr) > a(1 - t) + 2b,
\]
which rearranges to $t > 1 + 2b/a = c$, contradicting $t \le c$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proof}
Let $1 < t < t'$. Suppose first that $1 < t < t' < 3$. Choose an integer
\[
  a > \max\Bigl(\frac{2}{t' - t},\ \frac{6}{t' - 1},\ \frac{6}{3 - t'}\Bigr),
\]
and set $b = \lceil a(t' - 1)/2 \rceil - 1 \in \Z$. Since $a(t' - 1)/2 > 3$, we have $\lceil a(t' - 1)/2 \rceil \ge 4$ and hence $b \ge 3 \ge 2$. Since $a(3 - t')/2 > 3$, we have $a(t' - 1)/2 < a - 3 \in \Z$, so $\lceil a(t' - 1)/2 \rceil \le a - 3$ and hence $b \le a - 4 < a - 3$. By the definition of $b$, the inequalities $b < a(t' - 1)/2 \le b + 1$ hold, which is equivalent to $c < t' \le c + 2/a$ where $c = 1 + 2b/a$. We also have $c \ge t' - 2/a > t > 1$. Proposition~\ref{prop:upper} gives $H_{a,b} \in C_{t'}$, whereas Proposition~\ref{prop:lower} gives $H_{a,b} \notin C_t$, so $C_t \neq C_{t'}$.

Suppose next that $3 < t < t'$. By Lemma~\ref{lem:involution}, we have $1 < \tau(t') < \tau(t) < 3$. The previous paragraph produces a graph $G \in C_{\tau(t)} \setminus C_{\tau(t')}$, and Lemma~\ref{lem:involution} then yields $\overline{G} \in C_t \setminus C_{t'}$, so $C_t \neq C_{t'}$.

Finally, if $t < t' = 3$, Lemma~\ref{lem:3k2} gives $\overline{3K_2} \in C_t \setminus C_3$, while if $t \le 3 < t'$, Lemma~\ref{lem:3k2} gives $3K_2 \in C_{t'} \setminus C_t$. In every case $C_t \neq C_{t'}$. Thus no two distinct real numbers $t, t' > 1$ satisfy $C_t = C_{t'}$ (answering Open Question~3 in the negative), and injectivity of $t \mapsto C_t$ on $(1, \infty)$ yields $2^{\aleph_0}$ distinct classes $C_t$ (answering Open Question~2 in the affirmative).
\end{proof}

\section*{Verification and Acknowledgments}

The language model Gemini 4 Neon did the heavy lifting on both the proof and the prose; the author claims no mastery of the subject. A computer-checked Lean proof of the main result is archived at \url{https://doi.org/10.5281/zenodo.24877942}. The formalization is independently verified and registered in the Palomar Registry (\texttt{PALOMAR-2026-12-08-000021}, \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-08-000021&version=1}).


\begin{thebibliography}{9}

\bibitem{CH77}
V.~Chv\'atal and P.~L.~Hammer,
\emph{Aggregation of inequalities in integer programming},
in: Studies in Integer Programming (Proc. Workshop, Bonn, 1975),
Ann. Discrete Math., vol.~1, North-Holland, Amsterdam, 1977, pp.~145--162,
\href{https://doi.org/10.1016/S0167-5060(08)70731-3}{doi:10.1016/S0167-5060(08)70731-3}.

\bibitem{JS20}
R.~E.~Jamison and A.~Sprague,
\emph{Multithreshold graphs},
J. Graph Theory \textbf{94} (2020), no.~4, 518--530,
\href{https://doi.org/10.1002/jgt.22541}{doi:10.1002/jgt.22541}.

\bibitem{Pul20}
G.~J.~Puleo,
\emph{Some results on multithreshold graphs},
Graphs Combin. \textbf{36} (2020), no.~3, 913--919,
arXiv:1905.00099,
\href{https://doi.org/10.1007/s00373-020-02168-7}{doi:10.1007/s00373-020-02168-7}.

\end{thebibliography}
\end{document}